\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{five-flow-oddness-four}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{five-flow-oddness-four}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta}
\definecolor{ink}{HTML}{174D56}
\definecolor{accent}{HTML}{9B3815}
\definecolor{matchone}{RGB}{30,86,151}
\definecolor{matchtwo}{RGB}{177,83,18}
\definecolor{matchthree}{RGB}{21,119,85}
\usepackage[numbers,square]{natbib}
\usepackage{xurl,hyperref,cleveref}
\setkeys[tufte]{common}{caption=raggedright}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}
\declaretheorem[name=Conjecture,numbered=no]{conjecturenn}

\AtBeginDocument{%
}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{section}{Section}{Sections}
\crefname{figure}{Figure}{Figures}
\crefname{table}{Table}{Tables}
\crefname{appendix}{Appendix}{Appendices}
\setcitestyle{numbers,square}
\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{five-flow-oddness-four}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{five-flow-oddness-four}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{five-flow-oddness-four}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{five-flow-oddness-four}{Margin overlay patch failed}{}}
\makeatother

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\AddToHook{cmd/section/before}{\global\@gp@adaptivetrue}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@A19\endcsname{%
  Imran Allie.
  \href{https://doi.org/10.1016/j.disc.2018.10.014}{\emph{Oddness to resistance ratios in cubic graphs}}.
  Discrete Math. \textbf{342}(2) (2019), 387--392.}
\expandafter\def\csname paper@FMS18\endcsname{%
  Miquel A. Fiol, Giuseppe Mazzuoccolo and Eckhard Steffen.
  \href{https://doi.org/10.37236/6848}{\emph{Measures of edge-uncolorability of cubic graphs}}.
  Electron. J.~Combin. \textbf{25}(4) (2018), P4.54.}
\expandafter\def\csname paper@J76\endcsname{%
  Fran\c{c}ois Jaeger.
  \href{https://doi.org/10.1090/S0002-9939-1976-0427156-5}{\emph{Balanced valuations and flows in multigraphs}}.
  Proc. Amer. Math. Soc. \textbf{55}(1) (1976), 237--242.}
\expandafter\def\csname paper@J88\endcsname{%
  Fran\c{c}ois Jaeger.
  \emph{Nowhere-zero flow problems}.
  In \emph{Selected Topics in Graph Theory}, Vol.~3 (L.~W. Beineke and R.~J. Wilson, eds.), Academic Press, London, 1988, 71--95.}
\expandafter\def\csname paper@K04\endcsname{%
  Martin Kochol.
  \href{https://doi.org/10.1016/S0095-8956(03)00080-7}{\emph{Reduction of the $5$-flow conjecture to cyclically $6$-edge-connected snarks}}.
  J.~Combin. Theory Ser.~B \textbf{90}(1) (2004), 139--145.}
\expandafter\def\csname paper@LHHD15\endcsname{%
  Jiaao Li, Xinmin Hou, Zhen-Mu Hong and Xiaofeng Ding.
  \href{https://doi.org/10.1007/s00373-014-1464-7}{\emph{Parity subgraphs with few common edges and nowhere-zero $5$-flow}}.
  Graphs Combin. \textbf{31}(5) (2015), 1555--1566.}
\expandafter\def\csname paper@LM18\endcsname{%
  Robert Luko\v{t}ka and J\'an Maz\'ak.
  \href{https://doi.org/10.1016/j.dam.2018.02.021}{\emph{Weak oddness as an approximation of oddness and resistance in cubic graphs}}.
  Discrete Appl. Math. \textbf{244} (2018), 223--226. Statements are numbered as in
  \href{https://arxiv.org/abs/1602.02949v1}{arXiv:1602.02949v1}.}
\expandafter\def\csname paper@MS17\endcsname{%
  Giuseppe Mazzuoccolo and Eckhard Steffen.
  \href{https://doi.org/10.1002/jgt.22065}{\emph{Nowhere-zero $5$-flows on cubic graphs with oddness $4$}}.
  J.~Graph Theory \textbf{85}(2) (2017), 363--371.}
\expandafter\def\csname paper@S81\endcsname{%
  Paul D. Seymour.
  \href{https://doi.org/10.1016/0095-8956(81)90058-7}{\emph{Nowhere-zero $6$-flows}}.
  J.~Combin. Theory Ser.~B \textbf{30}(2) (1981), 130--135.}
\expandafter\def\csname paper@S10\endcsname{%
  Eckhard Steffen.
  \href{https://doi.org/10.1016/j.disc.2009.03.014}{\emph{Tutte's $5$-flow conjecture for highly cyclically connected cubic graphs}}.
  Discrete Math. \textbf{310}(3) (2010), 385--389.}
\expandafter\def\csname paper@T54\endcsname{%
  William T. Tutte.
  \href{https://doi.org/10.4153/CJM-1954-010-9}{\emph{A contribution to the theory of chromatic polynomials}}.
  Canad. J.~Math. \textbf{6} (1954), 80--91.}
\expandafter\def\csname paper@Z12\endcsname{%
  Cun-Quan Zhang.
  \href{https://doi.org/10.1017/CBO9780511863158}{\emph{Circuit Double Cover of Graphs}}.
  London Math. Soc. Lecture Note Ser. \textbf{399}, Cambridge University Press, Cambridge (2012).}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\Zf}{\mathbb{Z}_5}
\newcommand{\odd}{\operatorname{odd}}
\newcommand{\co}[1]{\overline{#1}}

\title[Graph Puzzles V.6-preview: Five-flows and weak oddness at most 4]{Graph Puzzles V.6-preview: Nowhere-zero $5$-flows on cubic graphs of weak oddness at most $4$}
\author{Nikolay Ulyanov + AI-Slop}
\date{28 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles V.6-preview: Nowhere-zero 5-flows on cubic graphs of weak oddness at most 4},
  pdfauthor={Nikolay Ulyanov + AI-Slop},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}
\begin{document}
\selectlanguage{english}
\maketitle
Nikolay Ulyanov\textsuperscript{*} + AI-Slop%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
Tutte's $5$-flow conjecture asserts that every bridgeless graph has a
nowhere-zero $5$-flow. An even factor of a cubic graph is a spanning
subgraph whose components are circuits and isolated vertices. We
prove that a bridgeless cubic graph has a nowhere-zero $5$-flow
whenever it has an even factor with at most four components of odd
order, that is, whenever its weak oddness in the sense of Luko\v{t}ka
and Maz\'ak is at most four. In particular, every bridgeless cubic
graph of oddness at most four has a nowhere-zero $5$-flow, which
Mazzuoccolo and Steffen proved for cyclically $6$-edge-connected
graphs. In a counterexample with the fewest vertices, Kochol's count
of the flows on the two shores of an edge cut excludes cyclic cuts
with fewer than six edges, and an even factor with the fewest isolated
vertices then yields a balanced valuation in the sense of Jaeger.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}

\narrowmeasure
A \emph{nowhere-zero $k$-flow} of a graph is an orientation of its
edges together with an assignment of values from
$\{1,\dots,k-1\}$ to the edges such that at every vertex the sum of
the values on the entering edges equals the sum on the leaving edges.
The following conjecture is due to Tutte~\bothcite[-1.4cm]{T54}.

\begin{conjecturenn}[Tutte's $5$-flow conjecture]
Every bridgeless graph has a nowhere-zero $5$-flow.
\end{conjecturenn}

Seymour~\bothcite[-1.7cm]{S81} proved that every bridgeless graph has a
nowhere-zero $6$-flow. The $5$-flow conjecture is equivalent to its
restriction to cubic graphs. By Kochol~\bothcite[-1.0cm]{K04},
a smallest cubic counterexample must be cyclically
$6$-edge-connected \citep[Theorem~3]{K04}. Thus every set of edges
whose deletion separates two circuits has at least six elements.

Let $G$ be a bridgeless cubic graph. An \emph{even factor} of $G$ is
a spanning subgraph in which every vertex has even degree. Its
components are circuits and isolated vertices. Luko\v{t}ka and
Maz\'ak~\bothcite[-1.4cm]{LM18} define the \emph{weak oddness}
$\omega_{\mathrm w}(G)$ as the least number of components of odd order
in an even factor of $G$. The \emph{oddness} $\omega(G)$ is the least
number of circuits of odd length in a $2$-factor of $G$. A $2$-factor
is an even factor, so $\omega_{\mathrm w}(G)\le\omega(G)$. Both
numbers are even, and each of them is zero exactly when $G$ is
$3$-edge-colourable, that is, when $G$ has a nowhere-zero $4$-flow.

\begin{theorem}\label{thm:main}
Let $G$ be a bridgeless cubic graph. If $G$ has an even factor with at
most four components of odd order, then $G$ has a nowhere-zero
$5$-flow.
\end{theorem}

\begin{corollary}\label{cor:oddness}
Every bridgeless cubic graph of oddness at most four has a
nowhere-zero $5$-flow.
\end{corollary}

Jaeger~\bothcite{J88} proved \Cref{cor:oddness} for graphs of oddness
at most two, and Li, Hou, Hong and Ding~\bothcite{LHHD15} proved
\Cref{thm:main} for even factors with at most two components of odd
order \citep[Lemma~2.4]{LHHD15}. Steffen~\bothcite{S10} proved that a
cyclically $k$-edge-connected cubic graph $G$ has a nowhere-zero
$5$-flow if $k\ge\tfrac52\omega(G)-3$, which for oddness four means
$k\ge7$. Mazzuoccolo and Steffen~\bothcite{MS17} proved
\Cref{cor:oddness} for cyclically $6$-edge-connected graphs
\citep[Theorem~1.2]{MS17}. With Kochol's
theorem this shows that a smallest cubic counterexample to the
$5$-flow conjecture has oddness at least six. These results do not settle the
cubic graphs of oddness four that have a cyclic cut with fewer than
six edges, because the smaller graphs that arise in Kochol's reduction
may have larger oddness.

\Cref{thm:main} and \Cref{cor:oddness} are equivalent as universal
statements. Luko\v{t}ka and Maz\'ak observe in
the proof of \citep[Theorem~1]{LM18} that the replacement of a vertex
by a triangle turns an isolated vertex of an even factor into a
circuit of length three. Applied to every isolated vertex of an even
factor with at most four odd components, it produces a bridgeless
cubic graph with a $2$-factor that has the same number of odd
components. Summing flow conservation over each new triangle shows
that a nowhere-zero $5$-flow of the new graph restricts to one of $G$.
We work with even factors throughout, because the
replacements at small cuts in our proof create isolated vertices of
the factor.

For a single graph the hypothesis of \Cref{thm:main} is weaker than
that of \Cref{cor:oddness}. Luko\v{t}ka and Maz\'ak asked whether a
cubic graph of weak oddness four and oddness at least six exists
\citep[Question~1]{LM18}, and Allie~\bothcite{A19} constructed
bridgeless cubic graphs of weak oddness four and arbitrarily large
oddness. In such a graph of oddness greater than four, expand the
isolated vertices of an even factor with four odd components one at a
time. At the first step at which the oddness falls to at most four,
contracting the new triangle raises it above four again.

\Cref{thm:main} also applies to every simple bridgeless cubic
graph that becomes $3$-edge-colourable after the deletion of at most
three edges: by results collected by Fiol, Mazzuoccolo and
Steffen~\bothcite{FMS18}, such a graph has weak oddness at most four
\citep[Theorems~7 and~23]{FMS18}.

The proof of \Cref{thm:main} considers a counterexample $G$ with the
fewest vertices and has two parts. The first part shows that $G$ has
no cyclic cut with fewer than six edges. Its method is that of Kochol.
For a cut with at most five edges, the number of nowhere-zero
$\Zf$-flows on one shore with prescribed values on the cut edges is an
integer combination of a few indicator functions
\citep[Lemma~2]{K04}, and the two shores of a cut of $G$ admit no
common tuple of values. Kochol replaces one shore by identifying ends
of cut edges and uses the minimality of $G$. In our setting the
smaller graph must also have an even factor with at most four odd
components, and the given factor provides one for some of these
identifications only. \Cref{sec:caps} introduces further
replacements, by a tree on two or three new vertices, and
\Cref{sec:cuts} treats the cuts with two to five edges in turn.

The second part follows the plan of Mazzuoccolo and
Steffen~\citep{MS17}. By a theorem of Jaeger~\bothcite{J76} it
suffices to find a map $\sigma\colon V(G)\to\{-1,1\}$ such that
$5\,\lvert\sum_{v\in X}\sigma(v)\rvert$ is at most three times the
number of edges leaving $X$, for every set $X$ of vertices. We take an
even factor with at most four odd components and, subject to this,
with the fewest isolated vertices. Such a factor has at most one
isolated vertex (\Cref{sec:frames}). It gives two maps $\sigma$, and a
set $X$ that violates the inequality for one of them is a shore of a
cut with six edges of a special form (\Cref{sec:valuations}). Two such
cuts, one for each map, divide the vertex set into four parts. Two of
these parts have at most three vertices each, and a count of the edges
between them gives a contradiction (\Cref{sec:corners}). Flows with
values in $\Zf$ enter through a theorem of Tutte: a graph has a
nowhere-zero $k$-flow if and only if it has a nowhere-zero flow with
values in $\ZZ_k$; see Zhang~\bothcite{Z12}, Theorem~C.1.4.

\adaptivemeasure
\section{Preliminaries}\label{sec:prelim}

\subsection{Graphs and cuts}

Graphs are finite and may have loops and parallel edges. Let
$G=(V,E)$ be a graph. A loop contributes two to the degree of its
vertex, and $G$ is \emph{cubic} if every vertex has degree three. For
$X\subseteq V$ we write $\co X=V\setminus X$, we write $E(X)$ for the
set of edges with both ends in $X$ and $\delta(X)$ for the set of
edges with exactly one end in $X$, and we put $d(X)=\lvert\delta(X)\rvert$.
The set $\delta(X)$ is a \emph{cut} with \emph{shores} $X$ and
$\co X$, and $G[X]$ is the subgraph with vertex set $X$ and edge set
$E(X)$. A \emph{bridge} is an edge $e$ with $\delta(X)=\{e\}$ for some
$X$, and a graph without bridges is \emph{bridgeless}. A graph is \emph{$3$-edge-connected} if $d(X)\ge3$ whenever
$\emptyset\ne X\ne V$.

A \emph{circuit} is a connected $2$-regular subgraph. A loop is a
circuit of length one, and two parallel edges form a circuit of length
two. The \emph{girth} of a graph is the length of a shortest circuit.
A cut $\delta(X)$ is \emph{cyclic} if both $G[X]$ and $G[\co X]$
contain circuits.

In a cubic graph, counting the ends of the edges at the vertices of
$X$ gives
\begin{equation}\label{eq:count}
  3\lvert X\rvert=2\lvert E(X)\rvert+d(X).
\end{equation}
In particular $d(X)\equiv\lvert X\rvert\pmod 2$, and $\lvert V\rvert$
is even.

\begin{lemma}\label{lem:forest}
Let $G$ be a cubic graph and let $X$ be a nonempty set of vertices
such that $G[X]$ contains no circuit. Then $d(X)\ge\lvert X\rvert+2$.
\end{lemma}

\begin{proof}
The graph $G[X]$ is a forest with $c\ge1$ components and
$\lvert X\rvert-c$ edges, so $d(X)=\lvert X\rvert+2c$
by~\eqref{eq:count}.
\end{proof}

\begin{lemma}\label{lem:basic}
Let $G$ be a cubic graph.
\begin{enumerate}
\item If $G$ has no cyclic cut with fewer than three edges, then $G$
  is $3$-edge-connected.
\item If $G$ has no cyclic cut with fewer than six edges and at least
  ten vertices, then the girth of $G$ is at least six.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $\emptyset\ne X\ne V$ with $d(X)\le2$. The cut $\delta(X)$ is
not cyclic, so one of its shores contains no circuit, and this shore
has a cut with at least three edges by \Cref{lem:forest}. This
contradicts $d(X)=d(\co X)\le2$.

(ii) Let $C$ be a circuit of length $k\le5$ and let $X=V(C)$. Every
vertex of $C$ is an end of at most one edge of $\delta(X)$, so
$d(X)\le k\le5$. The set $\co X$ is nonempty, because $G$ has at
least ten vertices, and $\delta(X)$ is not cyclic, so $G[\co X]$
contains no circuit. By \Cref{lem:forest},
$\lvert\co X\rvert\le d(X)-2\le3$. Then $G$ has at most eight
vertices, contrary to the hypothesis.
\end{proof}

\subsection{Flows}

Fix an orientation of $G$, so that every edge has a tail and a head.
For an abelian group $A$ and a map $\varphi\colon E\to A$ put
\[
  \partial\varphi(v)=\sum_{e\,:\,\text{tail of }e\text{ is }v}\varphi(e)
     \;-\sum_{e\,:\,\text{head of }e\text{ is }v}\varphi(e)
  \qquad(v\in V).
\]
The map $\varphi$ is an \emph{$A$-flow} if $\partial\varphi(v)=0$ for
every vertex $v$, and it is \emph{nowhere-zero} if $\varphi(e)\ne0$
for every edge $e$. Reversing an edge and negating its value keeps
both properties. In these terms $G$ has a nowhere-zero $k$-flow if and
only if it has a $\ZZ$-flow $\varphi$ with
$0<\lvert\varphi(e)\rvert<k$ for every edge $e$. By the theorem
of Tutte quoted in the introduction, a graph has a nowhere-zero
$5$-flow if and only if it has a nowhere-zero $\Zf$-flow. For
$X\subseteq V$ let $\delta^+(X)$ and $\delta^-(X)$ be the sets of
edges of $\delta(X)$ with tail in $X$ and with head in $X$. Then, for
every map $\varphi\colon E\to A$,
\begin{equation}\label{eq:cutsum}
  \sum_{v\in X}\partial\varphi(v)
  =\sum_{e\in\delta^+(X)}\varphi(e)-\sum_{e\in\delta^-(X)}\varphi(e),
\end{equation}
because the two ends of an edge of $E(X)$ contribute opposite values.

For a map $\sigma\colon V\to\ZZ$ and $X\subseteq V$ we write
$\sigma(X)=\sum_{v\in X}\sigma(v)$. Jaeger calls a map
$w\colon V\to\mathbb{R}$ a \emph{balanced valuation} of $G$ if
$\lvert w(X)\rvert\le d(X)$ for every $X\subseteq V$. He proved that a
nonempty loopless cubic graph has an orientation with a $\ZZ$-flow with values in
$\{p,\dots,q\}$, for integers $0<p<q$, if and only if it has a balanced
valuation with values $\pm(q+p)/(q-p)$ \citep[Proposition~4]{J76}.
The empty graph satisfies both conditions. At a vertex $v$ with a loop,
the third edge is a bridge, precluding a positive flow, and
$d(\{v\})=1$ precludes such a valuation. For $p=1$ and $q=4$ the valuation is $\tfrac53\sigma$ with
$\sigma\colon V\to\{-1,1\}$, and we obtain the following criterion.

\begin{lemma}[Jaeger]\label{lem:jaeger}
Let $G$ be a cubic graph and let $\sigma\colon V\to\{-1,1\}$. If
$5\lvert\sigma(X)\rvert\le3\,d(X)$ for every $X\subseteq V$, then $G$
has a nowhere-zero $5$-flow.
\end{lemma}

\subsection{Even factors}

Let $G$ be a cubic graph. We regard an even factor as its edge set: an
\emph{even factor} of $G$ is a set $F\subseteq E$ such that every
vertex is an end of zero or two edges of $F$, a loop counted twice.
The components of the graph $(V,F)$ are circuits and isolated
vertices; the latter are the \emph{isolated vertices of $F$}. We write
$\odd(F)$ for the number of components of $(V,F)$ with an odd number
of vertices. Since $\lvert V\rvert$ is even,
\begin{equation}\label{eq:parity}
  \odd(F)\ \text{is even.}
\end{equation}
The symmetric difference of two sets of edges in which every vertex
has even degree has the same property.

\section{Flows on the shores of a cut}\label{sec:shores}

Let $G$ be a cubic graph with a fixed orientation, and let
$X\subseteq V$ with $\delta(X)=\{e_1,\dots,e_d\}$. A \emph{flow on the
shore $X$} is a map $\psi\colon E(X)\cup\delta(X)\to\Zf\setminus\{0\}$
with $\partial\psi(v)=0$ for every $v\in X$; all edges at a vertex of
$X$ lie in $E(X)\cup\delta(X)$, so $\partial\psi(v)$ is defined. Its
\emph{port tuple} is $x=(x_1,\dots,x_d)$, where $x_i=\psi(e_i)$ if the
tail of $e_i$ lies in $X$ and $x_i=-\psi(e_i)$ otherwise. Thus $x_i$
is the value of $\psi$ on $e_i$ measured in the direction that leaves
$X$. By~\eqref{eq:cutsum} the port tuple belongs to
\[
  S_d=\bigl\{x\in(\Zf\setminus\{0\})^d : x_1+\dots+x_d=0\bigr\}.
\]
For $x\in S_d$ let $n_X(x)$ be the number of flows on the shore $X$
with port tuple $x$. If $\psi$ is a flow on the shore $X$ with port
tuple $x$, then $-\psi$ is one with port tuple $-x$, so
$n_X(-x)=n_X(x)$. We use the same numbering $e_1,\dots,e_d$ of the cut
edges for both shores.

\begin{lemma}\label{lem:glue}
If $n_X(x)>0$ and $n_{\co X}(x)>0$ for some $x\in S_d$, then $G$ has a
nowhere-zero $\Zf$-flow.
\end{lemma}

\begin{proof}
Let $\psi$ be a flow on the shore $X$ with port tuple $x$, and let
$\psi'$ be a flow on the shore $\co X$ with port tuple $-x$. If the
tail of $e_i$ lies in $X$, then $\psi(e_i)=x_i$, the head of $e_i$
lies in $\co X$, and $\psi'(e_i)=-(-x_i)=x_i$. If the head of $e_i$
lies in $X$, then $\psi(e_i)=-x_i=\psi'(e_i)$ in the same way. The two
maps agree on $\delta(X)$, and their union is a nowhere-zero
$\Zf$-flow of $G$.
\end{proof}

A partition $\mathcal{P}$ of $\{1,\dots,d\}$ is \emph{compatible}
with $x\in S_d$ if $\sum_{i\in B}x_i=0$ for every block $B$
of $\mathcal{P}$. A compatible partition has no block of size one, and
a partition is compatible with $x$ if and only if it is compatible
with $-x$.

\begin{lemma}[Kochol~{\citep[Lemma~2]{K04}}]\label{lem:kochol}
Let $X\subseteq V$ with $d(X)=d$. There are integers
$c_{\mathcal{P}}$, one for each partition $\mathcal{P}$ of
$\{1,\dots,d\}$ without blocks of size one, such that
\[
  n_X(x)=\sum_{\mathcal{P}\text{ compatible with }x}c_{\mathcal{P}}
  \qquad\text{for every }x\in S_d .
\]
\end{lemma}

Kochol states the lemma for a graph $G'$ with distinguished vertices
$w_1,\dots,w_d$ of degree one and for the nowhere-zero $\Zf$-flows of
$G'$ that are conserved at all other vertices. We apply it to the
graph formed by $G[X]$ and the cut edges, where $e_i$ joins its end in
$X$ to a new vertex $w_i$. The value that such a flow sends from $w_i$
into $X$ is $-x_i$, and compatibility does not change under $x\mapsto-x$.

For $x\in S_d$ we call two indices $i\ne j$ \emph{opposite in $x$} if
$x_i+x_j=0$. For $d\in\{2,3\}$ the only partition without blocks of size
one is the partition with one block, which is compatible with every
$x\in S_d$. For $d=4$ a \emph{pairing} is a partition of
$\{1,2,3,4\}$ into two pairs; the partitions without blocks of size
one are the partition with one block and the three pairings. A pairing $\{\{a,b\},\{a',b'\}\}$ is
\emph{satisfied} by $x\in S_4$ if $a$ and $b$ are opposite in $x$;
then $a'$ and $b'$ are opposite as well, since the entries of $x$ sum to
zero. For $d=5$ the partitions without blocks of size one are the
partition with one block and the ten partitions into a pair and a
triple, and such a partition is compatible with $x\in S_5$ exactly
when its pair is opposite in $x$. \Cref{lem:kochol} therefore has the
following consequences.

\begin{corollary}\label{cor:forms}
Let $X\subseteq V$ with $d(X)=d$.
\begin{enumerate}
\item If $d\in\{2,3\}$, then $n_X$ is constant on $S_d$.
\item If $d=4$, there are integers $C$ and $\beta_\pi$, one for each of
  the three pairings $\pi$, such that for every $x\in S_4$
  \begin{equation}\label{eq:form4}
    n_X(x)=C+\sum_{\pi\text{ satisfied by }x}\beta_\pi .
  \end{equation}
\item If $d=5$, there are integers $C$ and $\beta_{ij}=\beta_{ji}$, one
  for each pair of indices, such that for every $x\in S_5$
  \begin{equation}\label{eq:form5}
    n_X(x)=C+\sum_{\{i,j\}\text{ opposite in }x}\beta_{ij} .
  \end{equation}
\end{enumerate}
\end{corollary}

The next two lemmas concern functions of the forms~\eqref{eq:form4}
and~\eqref{eq:form5} only. The proof of \Cref{lem:four} extends the argument in
Kochol's concluding remarks \citep[pp.~144--145]{K04}.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:four}
Let $N_A,N_B\colon S_4\to\ZZ_{\ge0}$ be functions of the
form~\eqref{eq:form4}, neither of them identically zero, such that
$N_A(x)N_B(x)=0$ for every $x\in S_4$. Then, after an exchange of $A$
and $B$ if necessary, there is a pairing $\pi$ such that $N_A(x)>0$
exactly for the tuples $x$ that satisfy $\pi$, and $N_B(x)>0$ exactly
for the tuples that do not satisfy~$\pi$.
\end{lemma}

\begin{proof}
The tuple $(1,1,1,2)$ satisfies no pairing. For a pairing
$\pi=\{\{a,b\},\{a',b'\}\}$, the tuple with $x_a=1$, $x_b=4$,
$x_{a'}=2$, $x_{b'}=3$ satisfies $\pi$ and no other pairing, and the
tuple with $x_a=x_{a'}=1$ and $x_b=x_{b'}=4$ satisfies $\pi$ and
$\pi'=\{\{a,b'\},\{b,a'\}\}$ and does not satisfy the third pairing. So
every pairing is satisfied alone by some tuple, and every two pairings
are satisfied together by some tuple. No tuple satisfies all three
pairings, since $x_b=x_{a'}=x_{b'}=-x_a$ and $x_b+x_{a'}=0$ would give $x_a=0$.
Write
$C_A,\beta^A_\pi$ and $C_B,\beta^B_\pi$ for the coefficients of $N_A$
and $N_B$.

The values at $(1,1,1,2)$ are $C_A,C_B\ge0$ with $C_AC_B=0$; we may
assume $C_A=0$. Then $\beta^A_\pi\ge0$ for every pairing, as the value
of $N_A$ at a tuple that satisfies $\pi$ alone. Since $N_A$ is not
identically zero, $\beta^A_\pi>0$ for some pairing $\pi$, which we
fix. Now $N_A$ is positive at the tuple that satisfies $\pi$ alone and
at the tuples that satisfy $\pi$ and one further pairing $\pi'$. Hence
$N_B$ vanishes there, which gives $C_B+\beta^B_\pi=0$ and
$\beta^B_{\pi'}=0$ for both pairings $\pi'\ne\pi$. So $N_B(x)=C_B$ if
$x$ does not satisfy $\pi$ and $N_B(x)=0$ otherwise, and $C_B>0$
because $N_B$ is not identically zero. Finally $N_B$ is positive at
the tuple that satisfies $\pi'$ alone, so
$\beta^A_{\pi'}=0$ for $\pi'\ne\pi$, and $N_A(x)=\beta^A_\pi$ if $x$
satisfies $\pi$ and $N_A(x)=0$ otherwise.
\end{proof}

For $d=5$ we record three facts about a tuple $x\in S_5$.
\begin{enumerate}[label=\textup{(O\arabic*)}]
\item\label{O1} Two disjoint pairs are never both opposite in $x$,
  since the fifth entry would be zero.
\item\label{O2} For three distinct indices $i,j,k$, the tuple with
  $x_i=1$, $x_j=x_k=4$ and the other two entries equal to $3$ lies in
  $S_5$, and its opposite pairs are exactly $\{i,j\}$ and $\{i,k\}$.
\item\label{O3} For four distinct indices $i,j,k,l$, the tuple with
  $x_i=1$, $x_j=x_k=x_l=4$ and the fifth entry equal to $2$ lies in
  $S_5$, and its opposite pairs are exactly $\{i,j\}$, $\{i,k\}$ and
  $\{i,l\}$.
\end{enumerate}
The tuple $(1,1,1,1,1)$ lies in $S_5$ and has no opposite pair. We say
that a function $N\colon S_5\to\ZZ_{\ge0}$ \emph{realises} a pair
$\{i,j\}$ if $N(x)>0$ for some $x$ in which $i$ and $j$ are opposite.

\begin{lemma}\label{lem:five}
Let $N_A,N_B\colon S_5\to\ZZ_{\ge0}$ be functions of the
form~\eqref{eq:form5} such that $N_A(x)N_B(x)=0$ for every $x\in S_5$.
Suppose that there are three indices whose three pairs are realised by
$N_A$ and by $N_B$. Then, after an exchange of $A$ and $B$ if
necessary, there is a nonempty set $\Pi$ of pairwise disjoint pairs of
indices such that
\begin{enumerate}
\item every $x$ with $N_A(x)>0$ has an opposite pair that belongs to
  $\Pi$, and
\item no $x$ with $N_B(x)>0$ has an opposite pair that belongs to
  $\Pi$.
\end{enumerate}
\end{lemma}

The set $\Pi$ consists of one pair or of two disjoint pairs.

\begin{proof}
Write $C_A,\beta^A_{ij}$ and $C_B,\beta^B_{ij}$ for the coefficients.
The values at $(1,1,1,1,1)$ give $C_A,C_B\ge0$ and $C_AC_B=0$, and we
may assume $C_A=0$. Fix an index $i$ and put $a_j=\beta^A_{ij}$ and
$b_j=\beta^B_{ij}$ for the four indices $j\ne i$. By~\ref{O2}
and~\ref{O3}, the sum of any two and of any three of the numbers $a_j$
is a value of $N_A$, hence nonnegative, and the same sums of the
numbers $b_j$, increased by $C_B$, are values of $N_B$.

\emph{Claim 1.} If $a_j<0$ for some $j$, then $b_k=0$ for all
$k\ne i$, and $C_B=0$. Indeed $a_k\ge-a_j>0$ for the three indices
$k\ne i,j$. Every sum of three of the numbers $a$ is then positive,
and so is every sum of two of them that does not contain $a_j$. The
function $N_B$ vanishes at the corresponding tuples. The four
equations for the sums of three show that the four numbers $b_k$ are
equal, say to $b$, with $C_B+3b=0$, and an equation for a sum of two
gives $C_B+2b=0$. Hence $b=0$ and $C_B=0$.

\emph{Claim 2.} If $a_k\ge0$ for all $k\ne i$ and $a_j>0$, then
$b_k=0$ for $k\ne i,j$ and $b_j=-C_B$. Indeed all sums of two and of
three of the numbers $a$ that contain $a_j$ are positive, so
$C_B+b_j+b_k=0$ and $C_B+b_j+b_k+b_l=0$ for all distinct
$k,l\ne i,j$. Subtraction gives $b_l=0$, and then $C_B+b_j=0$.

Suppose first that $C_B=0$. Let $I_A$ be the set of indices $i$ with
$\beta^A_{ij}\ne0$ for some $j$, and define $I_B$ in the same way. By
Claims~1 and~2, applied at an index $i\in I_A$, all numbers $b_j$
vanish, so $I_A\cap I_B=\emptyset$. Let $\{p,q\}$ be a pair realised
by $N_A$, say by the tuple $x$. Since $C_A=0$ and $N_A(x)>0$, some
pair $\{s,t\}$ with $\beta^A_{st}\ne0$ is opposite in $x$,
and by~\ref{O1} it meets $\{p,q\}$. So $p$ or $q$ lies in $I_A$. In
the same way a pair realised by $N_B$ meets $I_B$. A pair realised by
both functions therefore has one index in $I_A\setminus I_B$ and the
other in $I_B\setminus I_A$. Three pairs on three indices cannot all
be of this kind, which contradicts the hypothesis.

So $C_B>0$. By Claim~1 all coefficients $\beta^A_{ij}$ are
nonnegative. Let $\Pi$ be the set of pairs $\{i,j\}$ with
$\beta^A_{ij}>0$. If two pairs $\{i,j\}$ and $\{i,k\}$ of $\Pi$ had a
common index, Claim~2 for $a_j>0$ would give $b_k=0$, and Claim~2 for
$a_k>0$ would give $b_k=-C_B\ne0$. So the pairs of $\Pi$ are pairwise
disjoint. The function $N_A$ realises a pair, so it is positive
somewhere, and $\Pi$ is nonempty because $C_A=0$. For the same reason
a tuple $x$ with $N_A(x)>0$ has an opposite pair in $\Pi$. Conversely,
if a pair of $\Pi$ is opposite in $x$, then $N_A(x)>0$, because all
coefficients of $N_A$ are nonnegative, and so $N_B(x)=0$.
\end{proof}

\section{Caps}\label{sec:caps}

\subsection{The shores of a small cyclic cut}

\begin{lemma}\label{lem:shore}
Let $d\in\{4,5\}$, let $G$ be a $3$-edge-connected cubic graph without
loops and without cyclic cuts with fewer than $d$ edges, and let
$\delta(X)$ be a cyclic cut with $d$ edges. Then
\begin{enumerate}
\item the graph $G[X]$ is connected and has no bridge;
\item the $d$ edges of $\delta(X)$ have $d$ distinct ends in $X$, so
  that $\lvert X\rvert\ge d$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $X$ were the union of two nonempty sets $X'$ and $X''$ without
edges between them, then $d=d(X')+d(X'')\ge6$. So $G[X]$ is connected.

Suppose that a vertex $u\in X$ is an end of two edges of $\delta(X)$.
As $G$ has no loop and $G[X]$ is connected with a circuit, $u$ has
exactly one edge to $X\setminus\{u\}$ and lies on no circuit of
$G[X]$. Then $G[X\setminus\{u\}]$ contains a circuit, the other shore
of $\delta(X\setminus\{u\})$ contains $\co X$ and hence a circuit, and
$d(X\setminus\{u\})=d-1$. This is a cyclic cut with fewer than $d$
edges, which proves~(ii).

Suppose that $g$ is a bridge of $G[X]$, so that $X$ is the union of
two nonempty sets $X'$ and $X''$ and $g$ is the only edge between
them. Then $d(X')+d(X'')=d+2$ and both terms are at least three, so
both are less than $d$. The complement of $X'$ contains $\co X$ and
hence a circuit, so $G[X']$ contains no circuit, and neither does
$G[X'']$. A circuit of $G[X]$ does not contain the bridge $g$, so it
lies in $G[X']$ or in $G[X'']$. This contradicts the choice of
$\delta(X)$ as a cyclic cut.
\end{proof}

\subsection{Caps and their flows}

Let $\delta(X)=\{e_1,\dots,e_d\}$ be a cut of a cubic graph $G$, and
let $u_i$ be the end of $e_i$ in $X$. A \emph{cap} of the shore $X$ is
a cubic graph $K$ obtained from $G[X]$ in the following way. The
indices $1,\dots,d$ are divided into \emph{joined pairs} and
\emph{attached indices}. For every joined pair $\{i,j\}$ we require
$u_i\ne u_j$ and add a new edge $e_{ij}$ with ends $u_i$ and $u_j$. We
add a set $W$ of new vertices and, for every attached index $i$, an
edge from $u_i$ to a vertex of $W$; we denote this edge again by $e_i$
and say that $i$ is \emph{attached} to that vertex. Finally we add
edges between vertices of $W$ so that every vertex of $W$ has degree
three. We use the following caps
(Figure~\hyperlink{gp:fig:caps}{1}).
\begin{itemize}[leftmargin=*,itemsep=1pt,topsep=3pt]
\item For $d=2$: the cap with the joined pair $\{1,2\}$ and
  $W=\emptyset$.
\item For $d=3$: the cap with one new vertex, to which all three
  indices are attached.
\item For $d=4$ and a pairing $\pi$: the \emph{pair cap} of $\pi$, in
  which the two pairs of $\pi$ are joined and $W=\emptyset$.
\item For $d=4$ and a pairing $\pi=\{\{a,b\},\{a',b'\}\}$: the
  \emph{tree cap} of $\pi$, with two adjacent new vertices $s$ and
  $t$, where $a,b$ are attached to $s$ and $a',b'$ to $t$.
\item For $d=5$ and a pair $\{p,q\}$: the \emph{pair cap} of
  $\{p,q\}$, with the joined pair $\{p,q\}$ and one new vertex to
  which the other three indices are attached.
\item For $d=5$, two disjoint pairs $\{a,b\}$, $\{a',b'\}$ and the
  fifth index $m$: the \emph{path cap} of $(ab\mid m\mid a'b')$, with
  a path $s\,t\,u$ of three new vertices, where $a,b$ are attached to
  $s$, the index $m$ to $t$, and $a',b'$ to $u$.
\end{itemize}

\begingroup
\makeatletter\let\@gp@floatpage\relax\makeatother
\begin{figure}[htbp]
\hypertarget{gp:fig:caps}{}%
\centering
\begin{tikzpicture}[x=.92cm,y=.92cm, every node/.style={font=\small},
  shore/.style={draw=ink,line width=.8pt,fill=ink!6},
  ed/.style={draw=black,line width=.8pt},
  nv/.style={circle,fill=accent,inner sep=1.7pt},
  ov/.style={circle,fill=black,inner sep=1.3pt}]
\begin{scope}
\draw[shore] (0,0) ellipse (1.05 and .42);
\node at (0,-.05) {$X$};
\foreach \x [count=\i] in {-.6,0,.6} {\node[ov] (a\i) at (\x,.36) {};}
\node[nv] (az) at (0,1.25) {};
\draw[ed] (a1)--(az) (a2)--(az) (a3)--(az);
\node[align=center] at (0,-1.05) {$d=3$\\[-2pt]new vertex};
\end{scope}
\begin{scope}[xshift=2.6cm]
\draw[shore] (0,0) ellipse (1.05 and .42);
\node at (0,-.05) {$X$};
\foreach \x [count=\i] in {-.75,-.25,.25,.75} {\node[ov] (b\i) at (\x,.33) {};}
\draw[ed] (b1) .. controls +(0,.75) and +(0,.75) .. (b2);
\draw[ed] (b3) .. controls +(0,.75) and +(0,.75) .. (b4);
\node[align=center] at (0,-1.05) {$d=4$\\[-2pt]pair cap};
\end{scope}
\begin{scope}[xshift=5.2cm]
\draw[shore] (0,0) ellipse (1.05 and .42);
\node at (0,-.05) {$X$};
\foreach \x [count=\i] in {-.75,-.25,.25,.75} {\node[ov] (c\i) at (\x,.33) {};}
\node[nv] (cs) at (-.5,1.2) {};
\node[nv] (ct) at (.5,1.2) {};
\draw[ed] (c1)--(cs) (c2)--(cs) (c3)--(ct) (c4)--(ct) (cs)--(ct);
\node[above=1pt] at (cs) {$s$};
\node[above=1pt] at (ct) {$t$};
\node[align=center] at (0,-1.05) {$d=4$\\[-2pt]tree cap};
\end{scope}
\begin{scope}[xshift=7.8cm]
\draw[shore] (0,0) ellipse (1.05 and .42);
\node at (0,-.05) {$X$};
\foreach \x [count=\i] in {-.84,-.42,0,.42,.84} {\node[ov] (d\i) at (\x,.3) {};}
\draw[ed] (d1) .. controls +(0,.7) and +(0,.7) .. (d2);
\node[nv] (dz) at (.42,1.25) {};
\draw[ed] (d3)--(dz) (d4)--(dz) (d5)--(dz);
\node[align=center] at (0,-1.05) {$d=5$\\[-2pt]pair cap};
\end{scope}
\begin{scope}[xshift=10.4cm]
\draw[shore] (0,0) ellipse (1.05 and .42);
\node at (0,-.05) {$X$};
\foreach \x [count=\i] in {-.84,-.42,0,.42,.84} {\node[ov] (e\i) at (\x,.3) {};}
\node[nv] (es) at (-.7,1.2) {};
\node[nv] (et) at (0,1.2) {};
\node[nv] (eu) at (.7,1.2) {};
\draw[ed] (e1)--(es) (e2)--(es) (e3)--(et) (e4)--(eu) (e5)--(eu)
  (es)--(et)--(eu);
\node[above=1pt] at (es) {$s$};
\node[above=1pt] at (et) {$t$};
\node[above=1pt] at (eu) {$u$};
\node[align=center] at (0,-1.05) {$d=5$\\[-2pt]path cap};
\end{scope}
\end{tikzpicture}
\caption{Caps of a shore $X$ of a cut with three, four and five
edges. The vertices drawn above $X$ are new.}
\end{figure}
\endgroup
\ifnum\value{figure}=1\relax\else
  \PackageError{graph-puzzles}{Check references to fig:caps}{}\fi

\begin{lemma}\label{lem:capflow}
Let $K$ be a cap of the shore $X$. If $K$ has a nowhere-zero
$\Zf$-flow, then there is a flow on the shore $X$ whose port tuple $x$
satisfies $x_i+x_j=0$ for every joined pair $\{i,j\}$, and
$x_i+x_j\ne0$ whenever $i$ and $j$ are the only two indices attached
to some vertex of $W$.
\end{lemma}

\begin{proof}
Orient the edges of $E(X)$ as in $G$, an attached edge $e_i$ with
$u_i$ as tail or head as in $G$, the edge $e_{ij}$ of a joined pair
from $u_i$ to $u_j$, and the edges between vertices of $W$
arbitrarily. Let $\varphi$ be a nowhere-zero $\Zf$-flow
of $K$. Define $\psi$ on $E(X)\cup\delta(X)$ as follows: $\psi$ agrees
with $\varphi$ on $E(X)$ and on the attached edges, and for a joined
pair $\{i,j\}$ the values $\psi(e_i)$ and $\psi(e_j)$ are chosen so
that the values leaving $X$ are $x_i=\varphi(e_{ij})$ and
$x_j=-\varphi(e_{ij})$. At $u_i$ the edge $e_i$ of $G$ then
contributes to $\partial\psi$ what $e_{ij}$ contributes to
$\partial\varphi$, and the same holds at $u_j$. So $\psi$ is a flow on
the shore $X$ in which every joined pair is opposite. Let $w\in W$ be
a vertex to which exactly $i$ and $j$ are attached, and let $g$ be its
third edge. The values entering $w$ along $e_i$ and $e_j$ are $x_i$
and $x_j$, so $\partial\varphi(w)=0$ gives $x_i+x_j=\pm\varphi(g)\ne0$.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}\label{lem:capbridge}
Let $G$ be a bridgeless cubic graph.
\begin{enumerate}
\item The two listed caps for $d=2$ and $d=3$ are bridgeless.
\item If $G[X]$ is connected and has no bridge, then the pair caps,
  the tree cap and the path cap are bridgeless.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $g$ be an edge of the cap $K$ and suppose
$\delta_K(Y)=\{g\}$ for some $Y\subseteq V(K)$. For $d=3$ let $Y'$ be
obtained from $Y$ by replacing the new vertex, if it lies in $Y$, by
the set $\co X$; then $\delta_G(Y')=\{g\}$. For $d=2$ and
$g\ne e_{12}$ the set $Y$ contains both or none of $u_1,u_2$, and
$\delta_G(Y\cup\co X)=\{g\}$ or $\delta_G(Y)=\{g\}$, respectively.
For $g=e_{12}$ we may assume $u_1\in Y$ and $u_2\notin Y$, and then
$\delta_G(Y)=\{e_1\}$. In each case $G$ has a bridge.

(ii) Delete one edge from the cap. The graph $G[X]$ without this edge
is connected. In each of the four caps every vertex of $W$ is still
joined to $X$, by an attached edge or by a path through $W$ that ends
with an attached edge. So the cap without the edge is connected.
\end{proof}

\subsection{The factor in a cap}

Let $F$ be an even factor of $G$. Summing the degrees in $(V,F)$ over
$X$ shows that the number $f=\lvert F\cap\delta(X)\rvert$ is even. We
write $r(X)$ for the number of components of $(V,F)$ of odd order
whose vertices all lie in $X$. Then
\begin{equation}\label{eq:rsum}
  r(X)+r(\co X)\le\odd(F).
\end{equation}
If the ends $u_1,\dots,u_d$ are distinct, then in the graph
$(X,F\cap E(X))$ the vertices $u_i$ with $e_i\in F$ have degree one
and all other vertices have degree zero or two. Its components are
then circuits, isolated vertices and $f/2$ paths, the \emph{factor
paths} of $X$, each of which joins two of the vertices $u_i$ with
$e_i\in F$. Factor paths are used for cuts with four and five edges,
where the ends are distinct by \Cref{lem:shore}; the definitions and
\Cref{lem:capfactor} below do not need distinct ends.

Let $K$ be a cap of the shore $X$ in which every joined pair
$\{i,j\}$ has $e_i,e_j\in F$ or $e_i,e_j\notin F$. A \emph{capped
factor} is an even factor $F_K$ of $K$ that consists of the edges of $F\cap E(X)$, the
attached edges $e_i$ with $e_i\in F$, the edges $e_{ij}$ of the joined
pairs with $e_i,e_j\in F$, and some edges between vertices of $W$.
We call a component of $(V(K),F_K)$ \emph{new} if it contains a vertex
of $W$ or an edge $e_{ij}$.

\begin{lemma}\label{lem:capfactor}
Let $F$ be an even factor of $G$ with $\odd(F)\le4$, let $F_K$ be a
capped factor of a cap $K$ of the shore $X$, and let $\nu$ be the
number of new components of odd order. If $\nu\le1$, or $\nu\le2$ and
$r(X)\le3$, then $\odd(F_K)\le4$.
\end{lemma}

\begin{proof}
A component of $(V(K),F_K)$ that is not new has all its vertices in
$X$. None of them is $u_i$ for an index $i$ with $e_i\in F$: if $i$ is
attached, the edge $e_i$ of $F_K$ leads to $W$, and if $i$ belongs to
a joined pair $\{i,j\}$, then $e_j\in F$ and the edge $e_{ij}$ belongs
to $F_K$. So the component is a component of $(V,F)$ inside $X$, and
$\odd(F_K)\le r(X)+\nu$. Here $r(X)\le4$, so the bound is at most
five in both cases, and $\odd(F_K)$ is even by~\eqref{eq:parity}.
\end{proof}

From now on a \emph{minimum counterexample} is a bridgeless cubic
graph that has an even factor with at most four odd components and no
nowhere-zero $5$-flow, with the fewest vertices among all such graphs.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:usecap}
Let $G$ be a minimum counterexample, $F$ an even factor of $G$ with
$\odd(F)\le4$, and $K$ a bridgeless cap of a shore $X$ with fewer
vertices than $G$. If $K$ has a capped factor with $\nu\le1$, or with
$\nu\le2$ and $r(X)\le3$, then there is a flow on the shore $X$ whose
port tuple has the properties stated in \Cref{lem:capflow}.
\end{lemma}

\begin{proof}
By \Cref{lem:capfactor} the cap $K$ is a bridgeless cubic graph with
an even factor with at most four odd components. It has fewer vertices
than $G$, so it has a nowhere-zero $5$-flow and hence a nowhere-zero
$\Zf$-flow. \Cref{lem:capflow} applies.
\end{proof}

\section{Cyclic cuts with fewer than six edges}\label{sec:cuts}

\begin{proposition}\label{prop:six}
A minimum counterexample has no cyclic cut with fewer than six edges.
\end{proposition}

Throughout this section $G$ is a minimum counterexample and $F$ is an
even factor of $G$ with $\odd(F)\le4$. The graph $G$ has no
nowhere-zero $\Zf$-flow, so by \Cref{lem:glue}
\begin{equation}\label{eq:disjoint}
  n_X(x)\,n_{\co X}(x)=0\qquad\text{for every cut }\delta(X)
  \text{ and every }x\in S_{d(X)} .
\end{equation}
The graph $G$ is connected: otherwise each component would be a
bridgeless cubic graph with fewer vertices and with an even factor
with at most four odd components, each component would have a
nowhere-zero $5$-flow, and so would $G$. It has no loop, because the
third edge at the vertex of a loop would be a bridge. So $G$ has no
cyclic cut with fewer than two edges, and every vertex set that
contains a circuit has at least two vertices.

We prove by induction on $d\in\{2,3,4,5\}$ that $G$ has no cyclic cut
with $d$ edges. Let $\delta(X)=\{e_1,\dots,e_d\}$ be such a cut, let
$u_i$ be the end of $e_i$ in $X$, and assume that $G$ has no cyclic
cut with fewer than $d$ edges. We say that the shore $X$
\emph{realises} a pair $\{i,j\}$ of indices if some flow on the shore
$X$ has a port tuple in which $i$ and $j$ are opposite, and for $d=4$
that it realises a pairing if some flow on $X$ has a port tuple that
satisfies it. As before $f=\lvert F\cap\delta(X)\rvert$.

\subsection{Two and three edges}

Let $d=2$. If $u_1=u_2$, the third edge at this vertex would be a
bridge of $G$, so $u_1\ne u_2$ and the cap $K$ of $X$ with the joined
pair $\{1,2\}$ is defined. It is bridgeless by \Cref{lem:capbridge}
and has fewer vertices than $G$. The set $F\cap E(X)$, together with
$e_{12}$ if $f=2$, is a capped factor with at most one new component.
By \Cref{lem:usecap} there is a flow on the shore $X$. For $d=3$ the
cap $K$ with one new vertex is bridgeless and has
$\lvert X\rvert+1<\lvert V\rvert$ vertices, since $\co X$ contains a
circuit. The set of edges of $F$ in $E(X)\cup\delta(X)$ is a capped
factor, and its only new component is the one that contains the new
vertex. Again there is a flow on the shore $X$.

The same holds for $\co X$. By \Cref{cor:forms}(i) the functions $n_X$
and $n_{\co X}$ are positive constants on $S_d$, which
contradicts~\eqref{eq:disjoint}.

\subsection{Four edges}

Let $d=4$. By \Cref{lem:basic} the graph $G$ is $3$-edge-connected,
and \Cref{lem:shore} applies to both shores: $G[X]$ is connected
without bridges, the ends $u_1,\dots,u_4$ are distinct, and
$\lvert X\rvert,\lvert\co X\rvert\ge4$. A pairing \emph{respects $F$}
if for each of its pairs $\{i,j\}$ the edges $e_i$ and $e_j$ both
belong to $F$ or both lie outside $F$. For $f\in\{0,4\}$ every pairing respects $F$, and for
$f=2$ exactly one does.

\begin{lemma}\label{lem:pair4}
Let $\pi$ be a pairing that respects $F$. If $f\le2$, or $r(X)\le3$,
or $f=4$ and for each pair $\{i,j\}$ of $\pi$ the vertices $u_i$ and
$u_j$ are ends of different factor paths, then the shore $X$ realises
$\pi$. In particular $X$
realises some pairing.
\end{lemma}

\begin{proof}
The pair cap of $\pi$ is bridgeless by \Cref{lem:capbridge} and has
$\lvert X\rvert$ vertices. The set $F\cap E(X)$ together with the
edges $e_{ij}$ of the pairs $\{i,j\}$ of $\pi$ with $e_i,e_j\in F$ is
a capped factor. It has no new component if $f=0$ and one if $f=2$.
If $f=4$, the two new edges close the two factor paths to one or two
circuits, and to one circuit if each pair of $\pi$ joins ends of
different factor paths. \Cref{lem:usecap} gives a flow on $X$ whose
port tuple satisfies $\pi$. A pairing as required exists for each
value of $f$.
\end{proof}

\begin{lemma}\label{lem:tree4}
Let $\pi=\{\{a,b\},\{a',b'\}\}$ be a pairing. Suppose that $f=2$ and
$\pi$ does not respect $F$, or that $f=4$ and $r(X)\le3$. Then some
flow on the shore $X$ has a port tuple that does not satisfy $\pi$.
\end{lemma}

\begin{proof}
The tree cap of $\pi$ is bridgeless and has
$\lvert X\rvert+2<\lvert V\rvert$ vertices. If $f=2$, each pair of
$\pi$ contains one edge of $F$; these two edges and the edge $st$,
together with $F\cap E(X)$, form a capped factor with one new
component. If $f=4$, the four attached edges together with
$F\cap E(X)$ form a capped factor with at most two new components. By
\Cref{lem:usecap} some flow on $X$ has a port tuple $x$ with
$x_a+x_b\ne0$.
\end{proof}

By \Cref{cor:forms}, the relation~\eqref{eq:disjoint} and
\Cref{lem:pair4}, the functions $n_X$ and $n_{\co X}$ satisfy the
hypotheses of \Cref{lem:four}. Let $A$ and $B$ be the two shores,
named so that for some pairing $\pi$ every flow on $A$ has a port
tuple that satisfies $\pi$ and no flow on $B$ has one. If $\pi$
respects $F$ and either $f\le2$ or $r(B)\le3$, this contradicts
\Cref{lem:pair4} for the shore $B$. If $\pi$ does not respect $F$,
then $f=2$, and \Cref{lem:tree4} for the shore $A$ gives a
contradiction. In the remaining case $f=4$ and $r(B)=4$, so $r(A)=0$
by~\eqref{eq:rsum}, and \Cref{lem:tree4} for the shore $A$ gives a
contradiction again.

\subsection{Five edges}

Let $d=5$. As before, $G$ is $3$-edge-connected, both $G[X]$ and
$G[\co X]$ are connected without bridges, the ends $u_1,\dots,u_5$ are
distinct, and $\lvert X\rvert,\lvert\co X\rvert\ge5$. Here
$f\in\{0,2,4\}$. We call $i$ a \emph{factor index} if $e_i\in F$.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:pair5}
\begin{enumerate}
\item If $f=0$, the shore $X$ realises every pair.
\item If $f=2$, the shore $X$ realises every pair of indices that are
  not factor indices.
\item If $f=4$, the shore $X$ realises every pair of factor indices
  with at most one exception, and without exception if $r(X)\le3$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\{p,q\}$ be a pair as in the statement, and let $z$ be the new
vertex of its pair cap $K$. The cap is bridgeless and has
$\lvert X\rvert+1$ vertices. For $f=0$ the set $F\cap E(X)$ is a
capped factor, and its only new component is the isolated vertex $z$.
For $f=2$ and $e_p,e_q\notin F$ the set $F\cap E(X)$ together with the
two attached edges of $F$ is a capped factor with one new component.
In both cases \Cref{lem:usecap} applies.

Let $f=4$ and $e_p,e_q\in F$. The set $F\cap E(X)$ together with
$e_{pq}$ and the two attached edges of $F$ is a capped factor with at
most two new components, so $X$ realises $\{p,q\}$ if $r(X)\le3$. If
$u_p$ and $u_q$ are ends of different factor paths, there is only one
new component, and $X$ realises $\{p,q\}$. Let $P_1$ and $P_2$ be the
two factor paths. If $u_p$ and $u_q$ are the ends of $P_1$, the new
components are a circuit with vertex set $V(P_1)$ and a circuit with
vertex set $V(P_2)\cup\{z\}$, and $X$ realises $\{p,q\}$ unless both
have odd order, that is, unless $\lvert V(P_1)\rvert$ is odd and
$\lvert V(P_2)\rvert$ is even. For the pair of the ends of $P_2$ the
exception requires $\lvert V(P_2)\rvert$ odd. So at most one of the
two pairs is an exception.
\end{proof}

\begin{lemma}\label{lem:path5}
Let $\{a,b\}$ and $\{a',b'\}$ be disjoint pairs and $m$ the fifth
index. Suppose that
\begin{enumerate}
\item $f=2$, and each of the two pairs contains exactly one factor
  index, or
\item $f=4$, $r(X)\le3$, the indices $a,b,m$ are factor indices and
  exactly one of $a',b'$ is a factor index.
\end{enumerate}
Then some flow on the shore $X$ has a port tuple in which neither
$\{a,b\}$ nor $\{a',b'\}$ is opposite.
\end{lemma}

\begin{proof}
The path cap of $(ab\mid m\mid a'b')$ is bridgeless and has
$\lvert X\rvert+3<\lvert V\rvert$ vertices. In case~(i) the two
attached edges of $F$ and the edges $st$, $tu$, together with
$F\cap E(X)$, form a capped factor with one new component. In
case~(ii) the four attached edges of $F$ and the edge $tu$, together
with $F\cap E(X)$, form a capped factor with at most two new
components. \Cref{lem:usecap} and \Cref{lem:capflow} give the flow.
\end{proof}

We now derive a contradiction. If $f=4$, at most one of the two shores
has $r=4$ by~\eqref{eq:rsum}, so by \Cref{lem:pair5}(iii) both shores
realise all pairs of factor indices with at most one exception in
total, and among four factor indices there are three whose three pairs
are realised by both shores. For $f=0$ any three indices have this
property, and for $f=2$ the three indices outside the factor have it.
By \Cref{cor:forms} and~\eqref{eq:disjoint}, the functions $n_X$ and
$n_{\co X}$ satisfy the hypotheses of \Cref{lem:five}. Let $A$ and $B$
be the two shores, named so that for a nonempty set $\Pi$ of pairwise
disjoint pairs
\begin{enumerate}[label=\textup{(\alph*)}]
\item every flow on $A$ has a port tuple with an opposite pair in
  $\Pi$, and
\item no flow on $B$ has a port tuple with an opposite pair in $\Pi$.
\end{enumerate}

\emph{Case $f=0$.} The shore $B$ realises a pair of $\Pi$ by
\Cref{lem:pair5}(i), against~(b).

\emph{Case $f=2$.} Let $g_1,g_2$ be the factor indices and let $I$ be
the set of the other three indices. By \Cref{lem:pair5}(ii) and~(b),
no pair of $\Pi$ is contained in $I$. By \Cref{lem:pair5}(ii)
and~(a), each pair $\{i,j\}\subseteq I$ is opposite in a port tuple of
a flow on $A$ together with a pair of $\Pi$, and by~\ref{O1} this pair
of $\Pi$ meets $\{i,j\}$. Hence $\Pi\ne\{\{g_1,g_2\}\}$. The pairs of
$\Pi$ are pairwise disjoint and none of them lies in $I$, so every
pair of $\Pi$ consists of one factor index and one index of $I$. One
such pair $\{g,i\}$ does not meet the pair $I\setminus\{i\}$, so
$\Pi=\{\{g_1,i\},\{g_2,j\}\}$ with distinct $i,j\in I$.
\Cref{lem:path5}(i), applied to the shore $A$ and these two pairs,
contradicts~(a).

\emph{Case $f=4$.} Let $o$ be the index outside the factor, and let
$t_1,t_2,t_3$ be factor indices whose three pairs are realised by both
shores. Suppose that no pair of $\Pi$ consists of two factor indices.
Then every pair of $\Pi$ contains $o$, so $\Pi=\{\{o,g\}\}$ for one
factor index $g$. Two of the indices $t_1,t_2,t_3$ differ from $g$,
and by~(a) their pair is opposite, in a port tuple of a flow on $A$,
together with $\{o,g\}$. This contradicts~\ref{O1}.

So $\Pi$ contains a pair $\{a,b\}$ of factor indices. By~(b) the
shore $B$ does not realise it. By \Cref{lem:pair5}(iii) we have
$r(B)=4$, hence $r(A)=0$, and $B$ realises every other pair of factor
indices. Let $h_1,h_2$ be the other two factor indices. A second pair
of $\Pi$ is disjoint from $\{a,b\}$ and, by~(b), different from
$\{h_1,h_2\}$, so it is $\{o,h\}$ with $h\in\{h_1,h_2\}$. If $\Pi$ has
no second pair, put $h=h_1$. Let $m$ be the factor index different
from $a,b,h$. \Cref{lem:path5}(ii), applied to the shore $A$ and the
path cap of $(ab\mid m\mid o\,h)$, gives a flow on $A$ in whose port
tuple no pair of $\Pi$ is opposite. This contradicts~(a) and completes
the proof of \Cref{prop:six}.

\section{Frames}\label{sec:frames}

In the remaining sections $G$ is a minimum counterexample. By
\Cref{prop:six} it has no cyclic cut with fewer than six edges. It is
connected and has no loop, and it is $3$-edge-connected by
\Cref{lem:basic}. We fix an even factor $F$ of $G$ with $\odd(F)\le4$
and, subject to this, with the fewest isolated vertices, and we put
$M=E\setminus F$. A vertex on a circuit of $F$ is an end of exactly
one edge of $M$, and an isolated vertex of $F$ is an end of three.

A \emph{frame} is a set $N\subseteq F$ of pairwise disjoint edges
that contains, from every circuit $C$ of $F$, edges covering all
vertices of $C$ if $C$ has even length, and all vertices of $C$ but
one if $C$ has odd length. The vertices of the odd circuits that $N$
does not cover are the \emph{missed vertices}. Every vertex of an odd
circuit can be chosen as its missed vertex. The \emph{terminals} are
the missed vertices and the isolated vertices of $F$, and $T$ denotes
the set of terminals; thus $\lvert T\rvert=\odd(F)$ is $0$, $2$ or
$4$. For a frame $N$ we put
\[
  R=F\setminus N\qquad\text{and}\qquad H=(V,M\cup N).
\]
An odd circuit of $F$ has at least three vertices, and its missed
vertex $u$ has two neighbours $u^-$ and $u^+$ on it. The edges $u^-u$
and $uu^+$ belong to $R$, and every other vertex of a circuit of $F$
is an end of one edge of $N$ and of one edge of $R$. The components
of $(V,R)$ are therefore of three kinds
(Figure~\hyperlink{gp:fig:frame}{2}):
\begin{enumerate}[label=\textup{(R\arabic*)}]
\item\label{R1} the set $\{x\}$, for an isolated vertex $x$ of $F$;
\item\label{R2} the set $\{u^-,u,u^+\}$, for a missed vertex $u$;
\item\label{R3} sets of two vertices, neither of which is a terminal.
\end{enumerate}
Every terminal lies in a component of odd order, and every component
of odd order contains exactly one terminal. In $H$ an isolated vertex
of $F$ has degree three, a missed vertex has degree one, and every
other vertex has degree two, with one edge in $M$ and one in $N$.

\begingroup
\makeatletter\let\@gp@floatpage\relax\makeatother
\begin{figure}[htbp]
\hypertarget{gp:fig:frame}{}%
\centering
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\small},
  vx/.style={circle,fill=black,inner sep=1.3pt},
  tv/.style={circle,draw=accent,fill=white,line width=.9pt,inner sep=1.7pt},
  nn/.style={draw=ink,line width=2pt},
  rr/.style={draw=black,line width=.7pt},
  mm/.style={draw=accent,line width=.8pt,densely dashed}]
\begin{scope}
\foreach \i in {0,...,6} {\coordinate (c\i) at ({90-\i*360/7}:1.35);
  \coordinate (o\i) at ({90-\i*360/7}:1.95);}
\draw[rr] (c6)--(c0)--(c1) (c2)--(c3) (c4)--(c5);
\draw[nn] (c1)--(c2) (c3)--(c4) (c5)--(c6);
\foreach \i in {0,...,6} {\draw[mm] (c\i)--(o\i);}
\foreach \i in {1,...,6} {\node[vx] at (c\i) {};}
\node[tv] at (c0) {};
\node at ({90}:1.0) {$u$};
\node at ({90-360/7}:.98) {$u^+$};
\node at ({90+360/7}:.98) {$u^-$};
\end{scope}
\begin{scope}[xshift=5.4cm,yshift=-.15cm]
\node[tv] (x) at (0,0) {};
\node[above left=0pt] at (x) {$x$};
\foreach \a/\k in {90/1,210/2,330/3} {
  \node[vx] (a\k) at (\a:.75) {};
  \node[vx] (b\k) at (\a:1.5) {};
  \node[tv] (u\k) at (\a:2.25) {};
  \draw[mm] (x)--(a\k) (b\k)--(u\k);
  \draw[nn] (a\k)--(b\k);
}
\node[right=2pt] at (u1) {$u_1$};
\node[below=2pt] at (u2) {$u_2$};
\node[below=2pt] at (u3) {$u_3$};
\end{scope}
\end{tikzpicture}
\caption{A circuit of $F$ with its missed vertex $u$, and the
component of $H$ at an isolated vertex $x$ of $F$. Edges of $N$ are
heavy, edges of $R$ thin, edges of $M$ dashed.}
\end{figure}
\endgroup
\ifnum\value{figure}=2\relax\else
  \PackageError{graph-puzzles}{Check references to fig:frame}{}\fi

\begin{lemma}\label{lem:switch}
For every frame, no circuit of $H$ passes through an isolated vertex
of $F$.
\end{lemma}

\begin{proof}
Let $Z$ be the edge set of a circuit of $H$ through an isolated vertex
$x$ of $F$. The circuit avoids the missed vertices, which have degree
one in $H$. Put
\[
  F'=(F\setminus Z)\cup(Z\cap M)\qquad\text{and}\qquad
  N'=(N\setminus Z)\cup(Z\cap M).
\]
Since $Z\cap F=Z\cap N$, the set $F'$ is the symmetric difference of
$F$ and $Z$, so it is an even factor of $G$, and $N'\subseteq F'$. We
count the edges of $F'$ and of $N'$ at a vertex $v$. If $v$ is not on
the circuit, the edges of $F'$ and $N'$ at $v$ are those of $F$ and
$N$. If $v$ is on the circuit and is an isolated vertex of $F$, the
two edges of $Z$ at $v$ lie in $M$, and $v$ is an end of two edges of
$F'$. Otherwise $v$ is a vertex of a circuit of $F$ that $N$ covers,
$Z$ contains the edge of $M$ and the edge of $N$ at $v$, and $v$ is an
end of two edges of $F'$, one of them in $N'$. Hence the isolated
vertices of $F'$ are the isolated vertices of $F$ outside the circuit,
and $F'$ has fewer isolated vertices than $F$, because $x$ is on the
circuit. Moreover every vertex outside $T$ is an end of exactly one
edge of $N'$.

Let $K$ be the vertex set of a component of $(V,F')$ that contains no
terminal. The edges of $N'$ with an end in $K$ have both ends in $K$,
and every vertex of $K$ is an end of exactly one of them. So
$\lvert K\rvert$ is even. Every component of $(V,F')$ of odd order
therefore contains a terminal, and
$\odd(F')\le\lvert T\rvert=\odd(F)\le4$. This contradicts the choice
of $F$.
\end{proof}

\begin{lemma}\label{lem:iso}
The even factor $F$ has at most one isolated vertex. If $x$ is an
isolated vertex of $F$, then for every frame $\lvert T\rvert=4$, and
the component of $H$ that contains $x$ consists of three paths from
$x$ to the three missed vertices which pairwise share only the vertex
$x$.
\end{lemma}

\begin{proof}
Fix a frame, and let $K$ be a component of $H$ that contains $a\ge1$
isolated vertices of $F$. A circuit in $K$ that avoids these vertices
would have all its vertices of degree two in $H$ and would be a
component of $H$. So every circuit in $K$ passes through an isolated
vertex of $F$, and by \Cref{lem:switch} the graph $K$ is a tree. Its
vertices have degrees one, two and three, exactly $a$ of them have
degree three, and counting the edges of the tree shows that it has
$a+2$ vertices of degree one. These are missed vertices. If $F$ has
$m\ge1$ isolated vertices, there are thus at least $m+2$ missed
vertices, and $2m+2\le\lvert T\rvert\le4$. Hence $m=1$ and
$\lvert T\rvert=4$, and the component of the isolated vertex $x$ is a
tree with one vertex of degree three and three vertices of degree one,
which are the three missed vertices.
\end{proof}

When $F$ has an isolated vertex $x$, we call the three paths of
\Cref{lem:iso} the \emph{arms}. The components of $H$ can now be
listed. A component in which all degrees are two is a circuit. A
component without vertices of degree three that has a vertex of degree
one is a path between two missed vertices. The only other component is
the union of the three arms, if $F$ has an isolated vertex.

A frame is \emph{avoiding} if $F$ has no isolated vertex, or if for
the isolated vertex $x$ of $F$ and every missed vertex $u$ none of the
vertices $u^-,u,u^+$ is adjacent to $x$.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:avoid}
If the girth of $G$ is at least six, then there is an avoiding frame.
\end{lemma}

\begin{proof}
We may assume that $F$ has an isolated vertex $x$; it is the only one
by \Cref{lem:iso}. Let $C$ be an odd circuit of $F$; its length is at
least seven. If two neighbours of $x$ on $C$ are
joined by a path of $C$ with $k$ edges, this path and the two edges
from its ends to $x$ form a circuit of length $k+2$, so $k\ge4$. If
$x$ has no neighbour on $C$, any vertex of $C$ can be the missed
vertex. Otherwise let $y$ be a neighbour of $x$ on $C$ and let
$y,c_1,c_2,c_3$ be consecutive vertices of $C$. None of $c_1,c_2,c_3$
is a neighbour of $x$, and we take $c_2$ as the missed vertex of~$C$.
\end{proof}

\section{Two valuations}\label{sec:valuations}

Fix a frame $N$. In this section and the next we orient the edges of
$H$; these orientations are independent of the orientation of $G$ used
for flows. An orientation of $H$ is \emph{admissible} if at every
vertex of degree two in $H$ one edge enters and one leaves, and at a
vertex of degree three the three edges neither all enter nor all
leave. For an admissible orientation and a vertex $v$ let $\sigma(v)$
be the number of edges of $M$ that leave $v$ minus the number of edges
of $M$ that enter $v$. A vertex on a circuit of $F$ is an end of one
edge of $M$, and at an isolated vertex of $F$ two of the three edges
of $M$ have one direction and the third has the other. So
$\sigma\colon V\to\{-1,1\}$. Let $b(v)=\sigma(v)$ for $v\in T$ and
$b(v)=0$ for $v\notin T$.

For $X\subseteq V$ let $p(X)$, $q(X)$ and $\rho(X)$ be the numbers
of edges of $\delta(X)$ in $M$, in $N$ and in $R$, so that
$d(X)=p(X)+q(X)+\rho(X)$.

\begin{lemma}\label{lem:bounds}
For an admissible orientation and every $X\subseteq V$,
\begin{enumerate}
\item $\lvert\sigma(X)\rvert\le p(X)$;
\item $\lvert\sigma(X)-b(X)\rvert\le q(X)$;
\item $b(V)=0$, and $\lvert b(X)\rvert\le\tfrac12\lvert T\rvert$;
\item $\sigma(X)\equiv d(X)\pmod 2$.
\end{enumerate}
\end{lemma}

\begin{proof}
An edge of $M$ with both ends in $X$ contributes $1$ to $\sigma$ at
its tail and $-1$ at its head. So $\sigma(X)$ is the number of edges
of $M$ that leave $X$ minus the number of those that enter $X$, which
gives~(i) and $\sigma(V)=0$. Let $\tau(v)$ be the number of edges of
$N$ that leave $v$ minus the number of those that enter $v$. In the
same way $\lvert\tau(X)\rvert\le q(X)$ and $\tau(V)=0$. A vertex
outside $T$ has degree two in $H$, with one edge of $M$ and one edge
of $N$, one entering and one leaving; hence $\sigma(v)+\tau(v)=0$. A
terminal is an end of no edge of $N$, so $\tau(v)=0$. Thus
$\sigma=b-\tau$, which gives~(ii) and $b(V)=0$. As $b$ takes the
values $\pm1$ on $T$ and sums to zero, each value is taken
$\tfrac12\lvert T\rvert$ times, and~(iii) follows. Finally
$\sigma(X)\equiv\lvert X\rvert\equiv d(X)\pmod2$
by~\eqref{eq:count}.
\end{proof}

A set $X\subseteq V$ is \emph{bad} for an admissible orientation if
$5\lvert\sigma(X)\rvert>3\,d(X)$.

\begin{lemma}\label{lem:bad}
Let $X$ be a bad set for an admissible orientation. Then
\[
  d(X)=6,\qquad p(X)=4,\qquad q(X)=2,\qquad \rho(X)=0,\qquad
  \lvert b(X)\rvert=2 .
\]
In particular $\lvert T\rvert=4$, the set $X$ contains the two
terminals on which $b$ has one sign and neither of the other two, and
$X$ is a union of components of $(V,R)$.
\end{lemma}

\begin{proof}
Put $D=\lvert\sigma(X)\rvert$ and $d=d(X)$. Since $D>0$ and
$\sigma(\emptyset)=\sigma(V)=0$, the set $X$ is a nonempty proper
subset of $V$, and $d\ge3$. By \Cref{lem:bounds},
\[
  D\le p(X),\qquad D\le q(X)+\lvert b(X)\rvert\le q(X)+2,
\]
so $2D\le d+2$. With $5D>3d$ this gives $6d<10D\le5d+10$, that is,
$d\le9$, and
\[
  \tfrac35d<D\le\tfrac12(d+2),\qquad D\equiv d\pmod 2 .
\]
For $d=3,4,\dots,9$ the integers $D$ in the interval are $2$, $3$,
none, $4$, none, $5$, none, and only $d=6$, $D=4$ has the right
parity. Then $p(X)\ge4$ and $q(X)\ge4-\lvert b(X)\rvert\ge2$, and
$p(X)+q(X)+\rho(X)=6$ forces the stated values. From
$\lvert b(X)\rvert=2\le\tfrac12\lvert T\rvert$ we get
$\lvert T\rvert=4$, and $b(X)=\pm2$ means that $X$ contains both
terminals of one sign and none of the other. No edge of $R$ leaves
$X$.
\end{proof}

\begin{lemma}\label{lem:orient}
\begin{enumerate}
\item There is an admissible orientation.
\item If $\lvert T\rvert=4$, there are two admissible orientations
  with maps $b_1$ and $b_2$ such that the partition of $T$ into the
  two terminals with $b_1=1$ and the two with $b_1=-1$ differs from
  the corresponding partition for $b_2$.
\end{enumerate}
\end{lemma}

\begin{proof}
We orient each component of $H$. A circuit is oriented as a directed
circuit. A path between two missed vertices is oriented as a directed
path; its first and last edges belong to $M$, so $b=1$ at its first
vertex and $b=-1$ at its last vertex, and either end can be the first.
If $F$ has an isolated vertex $x$, with arms ending at the missed
vertices $u_1,u_2,u_3$, we choose an index $i$, orient the arm of
$u_i$ from $x$ to $u_i$ and the other two arms towards $x$. Then
$b(x)=b(u_i)=-1$ and $b=1$ at the other two missed vertices. These
orientations are admissible, which proves~(i).

Let $\lvert T\rvert=4$. If $F$ has no isolated vertex, the four
terminals are the ends of two path components, with ends $t_1,t_2$ and
$t_3,t_4$. Orienting the first path from $t_1$ to $t_2$ and the second
from $t_3$ to $t_4$, or from $t_4$ to $t_3$, gives the partitions
$\{t_1,t_3\},\{t_2,t_4\}$ and $\{t_1,t_4\},\{t_2,t_3\}$. If $F$ has an
isolated vertex, the choices $i=1$ and $i=2$ give the partitions
$\{x,u_1\},\{u_2,u_3\}$ and $\{x,u_2\},\{u_1,u_3\}$.
\end{proof}

\Needspace{10\baselineskip}
\section{Two bad sets}\label{sec:corners}

\begin{lemma}\label{lem:large}
If $\lvert T\rvert=4$, then $G$ has at least ten vertices and girth at
least six.
\end{lemma}

\begin{proof}
The four terminals lie in four different components of $(V,R)$. By
\Cref{lem:iso} at least three of them are missed vertices, whose
components have three vertices each by~\ref{R2}. So
$\lvert V\rvert\ge10$, and \Cref{lem:basic}(ii) applies.
\end{proof}

\begin{proof}[Proof of \Cref{thm:main}]
Suppose that the theorem fails, and let $G$, $F$ and $M$ be as in
\Cref{sec:frames}. The graph $G$ has no nowhere-zero $5$-flow, so by
\Cref{lem:jaeger} every admissible orientation, for every frame, has a
bad set. An admissible orientation exists by \Cref{lem:orient}(i), so
$\lvert T\rvert=4$ by \Cref{lem:bad}, and by \Cref{lem:large} the
graph $G$ has girth at least six; in particular it has no parallel
edges. By \Cref{lem:avoid} there is an avoiding frame $N$, which we
fix. Let $X_1$ and $X_2$ be bad sets for the two orientations of
\Cref{lem:orient}(ii).
By \Cref{lem:bad} the set $X_1$ contains exactly the two terminals of
one class of the first partition, and $X_2$ those of one class of the
second. As the partitions differ, each of the four sets
\[
  X_1\cap X_2,\qquad X_1\setminus X_2,\qquad X_2\setminus X_1,\qquad
  \co{X_1\cup X_2}
\]
contains exactly one terminal. We call these sets \emph{corners}. The
corners $X_1\cap X_2$ and $\co{X_1\cup X_2}$ are \emph{opposite}, and
so are $X_1\setminus X_2$ and $X_2\setminus X_1$.

Each corner $Q$ is a union of components of $(V,R)$, because $X_1$ and
$X_2$ are. By \ref{R1}--\ref{R3}, exactly one of these components has
odd order, so $\lvert Q\rvert$ and $d(Q)$ are odd. An edge contributes
to the sum of the cuts of two opposite corners at most what it
contributes to $d(X_1)+d(X_2)$, so
\[
  d(X_1\cap X_2)+d(\co{X_1\cup X_2})\le12
  \qquad\text{and}\qquad
  d(X_1\setminus X_2)+d(X_2\setminus X_1)\le12 .
\]
In each pair of opposite corners we choose one whose cut has at most
six, hence at most five, edges. Let $Q_1$ and $Q_2$ be the chosen
corners. Their union $S=Q_1\cup Q_2$ is one of the sets
$X_1,X_2,\co{X_1},\co{X_2}$, so by \Cref{lem:bad}
\begin{equation}\label{eq:S}
  d(S)=6,\qquad q(S)=2 .
\end{equation}

Let $Q$ be one of $Q_1,Q_2$. The complement $\co Q$ contains three
terminals in three different components of $(V,R)$, at least two of
which have three vertices, so $\lvert\co Q\rvert\ge7$. If $G[\co Q]$
contained no circuit, \Cref{lem:forest} would give $d(Q)\ge9$. So
$G[\co Q]$ contains a circuit, and $G[Q]$ contains none, because
$\delta(Q)$ has at most five edges and is not a cyclic cut. By
\Cref{lem:forest} and its proof, $\lvert Q\rvert\le3$, and if
$\lvert Q\rvert=3$ then $G[Q]$ is a tree. Since $\lvert Q\rvert$ is
odd and $Q$ is a union of components of $(V,R)$, we conclude
from \ref{R1}--\ref{R3} that
\begin{equation}\label{eq:corner}
  Q=\{u^-,u,u^+\}\ \text{for a missed vertex }u,\qquad\text{or}\qquad
  Q=\{x\},\qquad\text{or}\qquad Q=\{x,y,y'\},
\end{equation}
where $x$ is the isolated vertex of $F$ and $\{y,y'\}$ is a component
of $(V,R)$; in the last case $G[Q]$ is a tree with two edges.

\emph{Case 1: $Q_1=\{u^-,u,u^+\}$ and $Q_2=\{w^-,w,w^+\}$ for missed
vertices $u$ and $w$.} The circuit of $F$ through $u$ has at least six
vertices, since the girth is at least six. The vertices $u^-$ and
$u^+$ are covered by $N$, and the edge of $N$ at each of them joins it
to its other neighbour on this circuit. These are two different edges,
and their other ends lie outside $Q_1$. They also lie outside $Q_2$,
since $w$ is on another circuit of $F$. So two edges of $N$ leave $S$
at $Q_1$, two more leave $S$ at $Q_2$, and $q(S)\ge4$. This
contradicts~\eqref{eq:S}.

\emph{Case 2: one of the two corners contains the isolated vertex $x$
of $F$.} We may assume $x\in Q_1$. Then $Q_2=\{w^-,w,w^+\}$ for a
missed vertex $w$, and no vertex of $Q_2$ is adjacent to $x$, because
the frame is avoiding. If $Q_1=\{x\}$, the only edges of $G[S]$ are
$w^-w$ and $ww^+$, since $x$ has no neighbour in $Q_2$ and $G$ has no
triangle, and~\eqref{eq:count}
gives $d(S)=12-4=8$. This contradicts~\eqref{eq:S}. So
$Q_1=\{x,y,y'\}$, and the vertex $x$ has exactly one neighbour in
$Q_1$, because $G[Q_1]$ is a tree with two edges, one of which is
$yy'$. The set $S$ has six vertices, and $G[S]$ has six edges
by~\eqref{eq:count} and~\eqref{eq:S}. A graph with six vertices and
six edges contains a circuit, and a circuit of $G[S]$ has length six
and passes through $x$. So $x$ has two neighbours in $S$. But $x$ has
one neighbour in $Q_1$ and none in $Q_2$.

Both cases are impossible, and by~\eqref{eq:corner} there is no other
case, because $F$ has at most one isolated vertex. This proves the
theorem.
\end{proof}

\begin{proof}[Proof of \Cref{cor:oddness}]
A $2$-factor with at most four circuits of odd length is an even
factor with at most four components of odd order.
\end{proof}

\Needspace{10\baselineskip}
\begingroup
\fontsize{10}{12}\selectfont
\setlength{\bibsep}{4pt}

\endgroup
\end{document}